\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{booktabs,lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\newcommand{\Zp}{\mathbb Z_p}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{introcorollary}[introtheorem]{Corollary}

\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}

\newcommand{\Fp}{\mathbb F_p}
\allowdisplaybreaks[1]
\newcommand{\Z}{\mathbb Z}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\tr}{\mathsf T}
\newcommand{\vp}{v_p}
\newcommand{\E}{\mathcal E}
\newcommand{\eps}{\varepsilon}

\newcommand{\diag}{\operatorname{diag}}
\title[Adjacent indices of four binomial transforms]{The first correction at two adjacent indices of four Ap\'ery-like binomial transforms}
\date{December 29, 2026}
\keywords{Supercongruences, Euler polynomials, binomial transforms, harmonic sums, $p$-adic transfer matrices}
\subjclass[2020]{Primary 11A07, 11B65. Secondary 11B68, 11B83, 11S80}
\hypersetup{pdftitle={The first correction at two adjacent indices of four Apery-like binomial transforms},pdfauthor={Santiago Pineda Montoya and Vedran Mendusic}}
\begin{document}
\begin{abstract}
We evaluate the first correction to prime dilation for four binomial transforms of Gauss coefficients at a multiple of the prime and at the preceding index. For a prime $p\ge5$ and a positive integer $n$, the modulus is $p^{3+2v_p(n)}$. The same Euler polynomial governs both corrections. We compute a complete block as a power series in its two indices and show that its quadratic term survives reduction to two moments. Reflection of the transfer gives the second formula. An exact scalar in $\mathbb Z_p$ improves the remainder to order $3+3v_p(n)$. At the first level the formulas include all six congruences of Zhi-Hong Sun's Conjecture~7.1.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
Let $d\in\{2,3,4,6\}$, set $a=1/d$, $b=1-a$, $\tau=ab$, and define
\[
 h_k=\frac{(a)_k(b)_k}{k!^2},\quad A_k=C^kh_k,\qquad
 G_n=G_n^{(d)}=\sum_{k=0}^n(-1)^k\binom nk C^{n-k}A_k
 \quad(n\ge0).
\]
Here $(z)_k=\prod_{j=0}^{k-1}(z+j)$, with empty product one. The table fixes the scale and gives initial values. The expressions for $A_k$ follow by comparing consecutive ratios and the value at zero.
\[
\begin{array}{c@{\quad}r@{\quad}c@{\quad}r@{\quad}r}
\toprule d&C&A_k&G_1&G_2\\ \midrule
2&16&\binom{2k}k^2&12&164\\
3&27&\binom{2k}k\binom{3k}k&21&495\\
4&64&\binom{2k}k\binom{4k}{2k}&52&2980\\
6&432&\binom{3k}k\binom{6k}{3k}&372&148644\\\bottomrule
\end{array}
\]
Sun \cite[Conjecture~7.1]{Sun} asks for six congruences modulo $p^3$ at the indices $2p,3p,2p-1$ (see also \cite[Conjecture~3.10]{SunPre}). What are the two leading errors when one passes from $(G_n,G_{n-1})$ to $(G_{pn},G_{pn-1})$? The second coordinate needs a nonconstant multiplier even before its error is measured.

Throughout, $p\ge5$ is prime, $\vp(p)=1$ and $\vp(0)=+\infty$. Write
\[
 q=C^{p-1},\qquad r=\langle-a\rangle_p,\qquad
 \eps=(-1)^r,\qquad E=\E_{p-3}(a),
 \qquad \frac{2e^{zt}}{e^t+1}=\sum_{j\ge0}\E_j(z)\frac{t^j}{j!},
\]
where $\langle x\rangle_p\in\{0,\ldots,p-1\}$ represents $x\bmod p$. The Euler polynomials have coefficients in $\Z[1/2]$, by multiplying the generating series by $1+e^t$.
\subsection{Main results}
Divisibility of the multiplier by $p$ increases the precision of both congruences.
\begin{introtheorem}[Adjacent indices]\label{A}
For every $d$ in the table, prime $p\ge5$ and integer $n\ge1$, put $s=\vp(n)$. Modulo $p^{3+2s}$ one has
\begin{align}
 G_{pn}&\equiv G_n+\eps C E\,p^2n^2 G_{n-1},\label{rad}\\
 G_{pn-1}&\equiv\eps q^{2n}G_{n-1}+\frac{E}{C}\,p^2n^2 G_n.\label{term}
\end{align}
\end{introtheorem}
For $n=mp^{h-1}$ this gives at least $2h+1$ digits for every $m,h\ge1$. We prove Theorem~\ref{A} in \S\ref{proofs} from a more precise statement.
\begin{introtheorem}[Common scalar]\label{B}
For each $d,p$ as above there is a unique $\lambda=\lambda_{d,p}\in\Zp$ such that for every $n\ge1$, $s=\vp(n)$, modulo $p^{3+3s}$,
\begin{align}
 G_{pn}-G_n&\equiv p^2n^2\lambda G_{n-1},\label{br}\\
 G_{pn-1}-\eps q^{2n}G_{n-1}&\equiv
 \eps q^{2n} p^2n^2\lambda G_n/C^2.\label{bt}
\end{align}
Its reduction is $\lambda\equiv\eps CE\pmod p$. For $N=p^s$,
\[
 \lambda\equiv\frac{G_{pN}-G_N}{p^2N^2G_{N-1}}\pmod{p^{s+1}}.
\]
\end{introtheorem}
The proof in \S\ref{proofs} explains why only an off-diagonal coefficient is needed. The scalar congruences are consequences of an identity of restricted matrices.

Let $E_j^{\rm num}, U_j, s_j$ have exponential generating functions $1/\cosh t$, $1/(2\cosh t-1)$ and $\cosh t/\cosh(2t)$, respectively. Write $e=E^{\rm num}_{p-3}$, $u=U_{p-3}$, $v=s_{p-3}$ and $\eps_d=(-1)^{\langle-1/d\rangle_p}$.
\begin{introcorollary}[Sun's indices]\label{C}
For every prime $p>3$, modulo $p^3$,
\begin{align*}
 G^{(2)}_{2p}&\equiv164+3072\eps_2p^2 e,&
 G^{(2)}_{3p}&\equiv2352+94464\eps_2p^2 e,\\
 G^{(3)}_{2p}&\equiv495+20412\eps_3p^2 u.
\end{align*}
The four terminal evaluations are
\begin{align*}
 G^{(2)}_{2p-1}&\equiv12\eps_2\,16^{4(p-1)}+164p^2e,\\
 G^{(3)}_{2p-1}&\equiv21\eps_3\,27^{4(p-1)}+660p^2u,\\
 G^{(4)}_{2p-1}&\equiv52\eps_4\,64^{4(p-1)}+2980p^2v,\\
 G^{(6)}_{2p-1}&\equiv372\eps_6\,432^{4(p-1)}+\tfrac{82580}{3}p^2e .
\end{align*}
\end{introcorollary}
The conversions are in \S\ref{examples}. The signature-four terminal formula is additional to the six in \cite[Conjecture~7.1]{Sun}.

\subsection{Earlier work and scope}
Sun \cite[Theorems~6.1--6.2 and Remark~6.1]{Sun} treats prime indices and the preceding terms, crediting Liu and Ni \cite{LN} for the signature-two terminal evaluation. Mao and Li \cite{ML} obtained the three signature-two evaluations of Corollary~\ref{C}. Mao \cite[Theorem~1.4 in the preprint]{Mao} proved the $2p$ evaluations for $d=3,4,6$. The two terminal rows $d=3,6$ complete the comparison with the six statements of Sun.

At arbitrary heights Zheng \cite[Corollary~1.2]{Zheng} obtained the two-digit-per-level dilation for $d=2$. Our earlier paper \cite[Theorem~A and \S\S2--3]{PM} treats $d=3,4,6$ and constructs a reflected transfer. The split half-indices treated by Zheng \cite{ZhengCM} for $d=2$ and in \cite{Split} for $d=3,4,6$ form a different subsequence. Here we use the transfer method of \cite{PM} and give the details for all four signatures, including $(d,p)=(6,5)$. Recovery of Taylor coefficients from heights is also studied in \cite{Iwa} for other recurrences. Here we compute the first row modulo $p^3$ \emph{coefficientwise} and obtain a common scalar for the two coordinates. Sun's later questions \cite[Conjecture~4.1 and Remark~4.1]{SunNew} concern eight families at these two kinds of indices. We state our conclusions explicitly for the four $G$ families only.

\section{Proof strategy and dependencies}
First we evaluate a single digit before summing over the remaining digits. To turn that evaluation into a statement about an analytic matrix, we cancel poles in a rational moment reduction. Reflection of the recurrence then identifies the other row. Dashed borders indicate prior work, thin borders intermediate statements and heavier borders the main results.
\begin{center}
\begin{tikzpicture}[font=\small,>=Stealth,
 box/.style={draw,rounded corners=2pt,align=center,text width=38mm,minimum height=10mm,inner sep=3pt},
 result/.style={box,thick,fill=black!6},
 prior/.style={box,draw=citeblue,dashed}]
\node[box] (f) at (0,0) {Harmonic sums\\Lemmas \ref{quad}--\ref{mom}};
\node[box] (g) at (5,0) {Factorial units\\Lemma \ref{units}};
\node[prior] (p) at (10,0) {Transfer method\\\cite[\S\S2--3]{PM}};
\node[box] (w) at (2.5,-1.7) {Digit expansion\\Proposition \ref{digit}};
\node[box] (m) at (10,-1.7) {Moment reduction\\Lemma \ref{reduce}};
\node[box] (i) at (0,-3.5) {Independent seeds\\Lemma \ref{seeds}};
\node[box] (a) at (6,-3.5) {Pole cancellation\\Proposition \ref{analytic}};
\node[box] (s) at (6,-5.2) {Reflection\\Lemma \ref{sym}};
\node[result] (b) at (0,-5.2) {Theorem \ref{B}\\Common scalar};
\node[result] (t) at (0,-6.9) {Theorem \ref{A}\\Adjacent indices};
\node[result] (c) at (6,-6.9) {Corollary \ref{C}\\Sun's indices};
\draw[->] (f)--(w);\draw[->] (g)--(w);\draw[->] (p)--(m);
\draw[->] (w)--(i);\draw[->] (w)--(a);\draw[->] (m)--(a);
\draw[->] (i)--(a);\draw[->] (a)--(s);\draw[->] (s)--(b);
\draw[->] (b)--(t);\draw[->] (t)--(c);
\end{tikzpicture}
\end{center}
All estimates needed for the construction of \cite{PM} are proved below. In particular the earlier prime-power congruences are not assumptions in the proof.

\section{Four finite sums}
Put $H_j=\sum_{i=1}^j1/i$, $H_j^{(2)}=\sum_{i=1}^j1/i^2$ and
\[
 H=H_r,\qquad \alpha=(a+r)/p,\qquad B=H+p\alpha H_r^{(2)} .
\]
Empty sums are zero. We need a second-order calculation in a block of length $p$. We first work with a terminating parameter.

\begin{lemma}\label{quad}
For $0\le l<p$ let $c_j(l)=(-l)_j(1+l)_j/j!^2$. Then
\begin{align}
 \sum_{j=1}^l\frac{c_j(l)}j&=-2H_l,&
 \sum_{j=1}^l\frac{c_j(l)}{j^2}&=-2H_l^2,\label{two}\\
 \sum_{j=0}^l c_j(l)H_j^{(2)}&\equiv-\E_{p-3}(-l)\pmod p,\label{twoH}\\
 \sum_{j=1}^l c_j(l)\frac{H_{j-1}}j
 &\equiv2H_l^2+(-1)^l\E_{p-3}(-l)\pmod p.\label{twoK}
\end{align}
\end{lemma}
\begin{proof}
For an indeterminate $z$ set $c_j(l,z)=(-l)_j(1+l+z)_j/((1+z)_j j!)$.
Partial fractions give
\begin{equation}\label{partial}
 \sum_{j=0}^l c_j(l,z)\frac{x}{x+j}
   =\frac{l!}{(1+x)_l}\frac{(1+z-x)_l}{(1+z)_l}.
\end{equation}
Indeed after division by $x$ the right side has simple poles at $-j$ with residues
$(-1)^j\binom lj(1+z+j)_l/(1+z)_l=c_j(l,z)$ and vanishes at infinity. At $z=0$ the right side is $\prod_{i=1}^l(1-x/i)/(1+x/i)$, whose coefficients through degree two are $1,-2H_l,2H_l^2$. Comparing with $x/(x+j)=x/j-x^2/j^2+\cdots$ for $j>0$ proves \eqref{two}.

For $l>0$, put $P_j=\prod_{i=1}^j(1-l^2/i^2)$. By multiplying the rising factorials,
\[
 c_j(l)+c_j(l-1)=2(P_j-P_{j-1})\quad(1\le j\le l).
\]
Here $P_l=0$, $P_0=1$. Thus the left side $V_l$ of \eqref{twoH} satisfies
\[
 V_l+V_{l-1}=-2\sum_{j=1}^l P_{j-1}/j^2=-2/l^2,
\]
since $l^2 P_{j-1}/j^2=P_{j-1}-P_j$. The polynomial identity
$\E_k(x)+\E_k(x+1)=2x^k$ gives the same recurrence modulo $p$ for $-\E_{p-3}(-l)$. At $l=0$ both sides vanish since $\E_k(1-x)=(-1)^k\E_k(x)$ and $k=p-3$ is even and positive. This proves \eqref{twoH}.

To prove \eqref{twoK}, let $P(t)=\sum_j c_j(l)t^j$. The Leibniz rule or direct expansion gives
$P(t)=(d/dt)^l(t^l(1-t)^l)/l!$, so $P(1-t)=(-1)^lP(t)$. The linear functional sending $t^j$ to $(x)_j/j!$ sends $(1-t)^j$ to $(1-x)_j/j!$. Indeed summing the images with weights $z^j$ gives
$(1-z)^{-1}(1+z/(1-z))^{-x}=(1-z)^{x-1}$.
Consequently $T(x)=\sum_j c_j(l)(x)_j/j!$ satisfies $T(x)=(-1)^lT(1-x)$. The coefficient of $x^2$ on the left is the sum in \eqref{twoK}. On the right it equals
\[
 \frac{(-1)^l}2\sum_{j=0}^l c_j(l)(H_j^2-H_j^{(2)}).
\]
On the other hand
\[
 \sum_{j=0}^l c_j(l)\frac{j!}{(1+x)_j}
 =\frac{(x-l)_l}{(1+x)_l}
 =(-1)^l\prod_{i=1}^l\frac{1-x/i}{1+x/i}.
\]
The first equality is the terminating Vandermonde sum
$\sum_{j=0}^l(-1)^j\binom lj(y)_j/(z)_j=(z-y)_l/(z)_l$
at $y=1+l,z=1+x$.
For a direct proof multiply by $(z)_l/l!$ and take the coefficient of $t^l$ in
$(1-t)^{-z}\sum_{j\ge0}(y)_j(-t/(1-t))^j/j!=(1-t)^{y-z}$.
Comparison of quadratic coefficients now gives
$\sum c_j(l)(H_j^2+H_j^{(2)})=4(-1)^lH_l^2$.
Subtract twice \eqref{twoH} to obtain \eqref{twoK}.
\end{proof}

\begin{lemma}\label{mom}
Define the polynomial in the upper parameters
\[
 F(A,D,z)=\sum_{j=1}^{p-1}\frac{(A)_j(D)_j}{j!\,(1+z)_j j},
 \qquad \partial=\partial_A+\partial_D+2\partial_z.
\]
At $(a,b,0)$ we have
\begin{align*}
 F&\equiv-2B\pmod{p^2},&\partial F&\equiv0\pmod p,\\
 J:=\sum_{j=1}^{p-1}h_j/j^2&\equiv-2H^2\pmod p,&
 K:=\sum_{j=1}^{p-1}h_jH_{j-1}/j&\equiv2H^2+\eps E\pmod p.
\end{align*}
\end{lemma}
\begin{proof}
All Taylor coefficients at integral upper parameters and $z=0$ are integral since $j<p$. Put $s_0=p-1-r$. Then
\[
 H_{s_0}\equiv H_r+pH_r^{(2)}\pmod{p^2},\qquad
 H_{s_0}^{(2)}\equiv-H_r^{(2)}\pmod p.
\]
Indeed inversion permutes the nonzero residues, so their inverse squares sum to zero modulo $p$. Pairing $i$ with $p-i$ then gives $2H_{p-1}\equiv-pH_{p-1}^{(2)}\equiv0\bmod p^2$. Subtracting the last $r$ terms gives both formulas.

For $f(x)=F(x,1-x,0)$, \eqref{two} gives $f(-r)=-2H_r$ and $f(-r+p)=-2H_{s_0}$, the latter by symmetry. Thus $f'(-r)\equiv-2H_r^{(2)}\bmod p$ and $f(a)\equiv-2B\bmod p^2$.
Taking the coefficient of $x$ in \eqref{partial} gives
\[
 F(-l,1+l+z,z)=-H_l-\sum_{i=1}^l(i+z)^{-1}.
\]
Differentiating gives $(\partial_D+\partial_z)F\equiv H_r^{(2)}\bmod p$ at our point, by reducing $a$ to $-r$. Interchanging the upper parameters gives $(\partial_A+\partial_z)F\equiv H_{s_0}^{(2)}$. The two cancel. Reducing the remaining sums at $-r$ gives $J,K$ by Lemma~\ref{quad}.
\end{proof}

\section{The expansion of a complete block}
Write $w(n,k)=(-1)^k\binom nk C^{n-k}A_k$ for $0\le k\le n$. We use $\Zp\langle x,t\rangle$ for power series whose coefficients are integral and tend to zero as the total degree tends to infinity. Congruences in this ring hold coefficient by coefficient. Its elements can be evaluated at every integral pair.

\begin{lemma}\label{units}
There is a restricted series $D(x,t)$ taking the value $w(pn,pk)/w(n,k)$ at $(n,k)$, with
\[
 D(x,t)\equiv q^{x-t}\pmod{p^3},\qquad
 q^{-1}\equiv 1+2pB+2p^2H^2\pmod{p^3}.
\]
The linear part of $\log D$ is $(x-t)\log q$. In positive degree $N$ the coefficients of $D$ have valuation at least $2N/5$.
\end{lemma}
\begin{proof}
Let $F_i=\sum_{j=1}^{p-1}j^{-i}$ and let $S_i(z)$ denote the polynomial $\sum_{u=0}^{z-1}u^i$ continued from nonnegative integers. Set
\[
 g(z)=\sum_{i\ge1}(-1)^{i-1}\frac{p^i F_i}{i} S_i(z).
\]
Expressing $u^i$ in integral falling factorials of degrees $j\le i$ and summing divides the factorial of degree $j+1$ by $j+1$. Thus the $i$th summand has degree at most $i+1$ and valuation at least $i+\vp(F_i)-\vp(i)-\lfloor\log_p(i+1)\rfloor$.
This is at least three, using the preceding harmonic estimates for $i=1,2$, direct inspection for $3\le i\le 5$ and $i-2\log_5(i+1)>3$ for $i\ge6$.
For $i\ge6$ also $i-2\log_5(i+1)>(i+1)/2$ by comparison at six and differentiation. For smaller $i$ use the bound three. Hence $g$ is restricted with valuation in degree $N$ at least $\max(3,N/2)$.

Removing multiples of $p$ in $(pz)!$ gives for integral $z\ge0$
\[
 (pz)!=p^zz!\,((p-1)!)^z\exp g(z).
\]
Indeed the remaining product after extraction of $((p-1)!)^z$ is $\prod_{u=0}^{z-1}\prod_{j=1}^{p-1}(1+pu/j)$, whose logarithm is $g(z)$. Express $\binom xt A_t$ formally as a factorial ratio with arguments $L$ and multiplicities $m_L$, using the table. Each $L$ is integral linear in $x,t$ and $\sum m_LL=0$. Hence
\[
 D(x,t)=q^{x-t}\exp\Big(\sum_Lm_Lg(L)\Big)
\]
has the required values since $p$ is odd. Here $q^y=\exp(y\log q)$ for $q\in1+p\Zp$. The constant term of $g$ vanishes and the linear terms cancel by balance. A product of $j$ terms from $\sum m_Lg(L)$ in degree $N$ has valuation at least $\max(3j,N/2)$. Division by $j!$ loses at most $j/4$, leaving at least $2N/5$ and at least three for $j\ge1$ by integrality. The exponential of $(x-t)\log q$ has bound $3N/4$. This proves the estimates and first congruence.

The factorial formula gives $A_p\equiv A_1=C\tau\bmod p^3$. Independently, strip $p\alpha$ and $p(1-\alpha)$ from $(a)_p$ and $(b)_p$. Since the only units modulo $d$ are $\pm1$, the integer $(1+dr)/p$ between $1$ and $d-1$ is $1$ or $d-1$. Thus $\alpha(1-\alpha)=\tau$. With $s_0=p-1-r$ the remaining signed index lists give
\[
 h_p=\tau\binom{p-1}r^{-2}
 \prod_{\substack{-r\le j\le s_0\\j\ne0}}\left(1+\frac{p\alpha}j\right)
 \prod_{\substack{-s_0\le j\le r\\j\ne0}}\left(1+\frac{p(1-\alpha)}j\right).
\]
The logarithm of the inverse binomial square is $2pH+p^2H_r^{(2)}$ modulo $p^3$ by its product formula. The logarithms of the other products sum to $p(2\alpha-1)(H_{s_0}-H_r)$ modulo $p^3$, since the inverse-square sums vanish modulo $p$. Hence $h_p/\tau\equiv\exp(2pB)\bmod p^3$. For $p\nmid\tau$ comparison with $A_p=C^ph_p$ proves the claim. At $(d,p)=(6,5)$ one has $r=4$, $B\equiv0\bmod25$ and $432^2\equiv-1\bmod125$, giving it directly.
\end{proof}

For $i=0,1$ put
\[
 W_i(x,t)=D(x,t)\sum_{j=0}^{p-1}
 \frac{(p(t-x))_j(a+pt)_j(b+pt)_j}{(1+pt)_j^3}(pt+j)^i .
\]
Every denominator factor is a unit in the restricted ring. Denote by $[P]_n$ the sum of $w(n,k)P(n,k)$ over $0\le k\le n$.
\begin{proposition}\label{digit}
The block sums obey
\[
 [W_0]_n=G_{pn},\qquad [W_1]_n=pn(G_{pn}-CG_{pn-1})\quad(n\ge1).
\]
Their coefficients of degree $N$ have valuation at least $2N/5$. Moreover
\begin{equation}\label{mainW}
 W_0(x,t)\equiv 1+p^2\eps E\,x(x-t)\pmod{p^3}
\end{equation}
coefficientwise, and $W_0(x,x)$ has no linear term.
\end{proposition}
\begin{proof}
Taking consecutive ratios at $pk+j$ gives the displayed block products relative to $w(pn,pk)$. At $k=n$ only $j=0$ survives. For the first moment use $(n-k)w(n,k)=nCw(n-1,k)$ with zero extension. The degree estimate follows from Lemma~\ref{units}, since degree $N$ from the finite sum brings a factor $p^N$. On $x=t$ only the zeroth term survives, and $\log D(x,x)$ has zero linear part.

For $1\le j<p$, extract $-p(x-t)/j$ from $(p(t-x))_j/(1+pt)_j$. The remaining factor modulo $p^2$ is
\[
 \prod_{i=1}^{j-1}\left(1+\frac{p(t-x)}i\right)
 \prod_{i=1}^j(1+pt/i)^{-1}\equiv1-pxH_{j-1}-pt/j .
\]
For the other two denominator factors $(1+pt)_j^2\equiv j!(1+2pt)_j\bmod p^2$. Hence
\begin{align*}
 W_0/D
 &\equiv1-p(x-t)\big(F(a,b,0)+pt\partial F-pxK-ptJ\big)\\
 &\equiv1+2p(x-t)B+2p^2(x-t)^2H^2+p^2x(x-t)\eps E\pmod{p^3},
\end{align*}
where the derivative is evaluated at $(a,b,0)$ and we used Lemma~\ref{mom}. By Lemma~\ref{units} the first three terms are $q^{t-x}$ modulo $p^3$, as is seen by expanding the exponential. Multiplication by $D$ gives \eqref{mainW}.
\end{proof}
In particular, summation gives \eqref{rad} modulo $p^3$. To gain two digits each time $n$ acquires a factor of $p$, we must retain the order of vanishing at zero. Evaluating \eqref{mainW} only at integer pairs would lose this information.

\section{The two coordinates}
Put $G_{-1}=0$, $X(n)=(G_n,G_{n-1})^\tr$, $c=C^2$ and
\[
 Q(x)=C(2x(x+1)+1-\tau),\quad
 L(x)=\begin{pmatrix} Q(x)/(x+1)^2&-cx^2/(x+1)^2\\1&0\end{pmatrix},
 \]
and $M_j(x)=L(x+j-1)\cdots L(x)$ with $M_0=I$. We use the recurrence $X(n+j)=M_j(n)X(n)$.
To check it, put $f(z)=\sum h_kz^k$. Its coefficient ratio gives $z(1-z)f''+(1-2z)f'-\tau f=0$. Summing the binomial transform gives $Y(t)=\sum G_nt^n=(1-Ct)^{-1}f(-Ct/(1-Ct))$. Writing $v=1-Ct$ gives $Y'=Cv^{-2}f-Cv^{-3}f'$ and $Y''=2C^2v^{-3}f-4C^2v^{-4}f'+C^2v^{-5}f''$. Substituting yields
\[
 t v^2Y''+v(1-3Ct)Y'+(ct-C(1-\tau))Y=0.
\]
The coefficient of $t^n$ is $(n+1)^2G_{n+1}-Q(n)G_n+cn^2G_{n-1}$.

\begin{lemma}[Rational reduction]\label{reduce}
There are rational rows $U_j(x)$ with $[t^j]_n=U_j(n)X(n)$ for $n\ge j$. They satisfy
\[
 U_0=(1,0),\quad U_1=x(1,-C),\qquad U_j(0)=0\quad(j>0).
\]
For $j\ge1$ the denominator divides $\prod_{i=1}^{j-1}(x-i)$ with integral polynomial numerator over that product. Its degree is at most $2j-1$. Polynomial parts are integral of degree at most $j$, and residues for $j\ge2$ have valuation at least $-\vp((j-2)!)$.
\end{lemma}
\begin{proof}
The first moment was computed above. Multiply the identity
$(k+1)^3w(n,k+1)=(k-n)(k+a)(k+b)w(n,k)$ by $(k+1)^i$ and sum. It gives
\[
 [(t-x)(t+a)(t+b)(t+1)^i-t^{i+3}]_n=0\qquad(i\ge0).
\]
The coefficient of $t^{i+2}$ is $i+1-x$, and all lower coefficients are affine in $x$.
Thus at $j=i+2$ bringing the lower rows to a common denominator through $x-(j-2)$ and dividing by $x-(j-1)$ gives the asserted denominator and degree by induction. The constant coefficient in $t$ is $-\tau x$, giving vanishing at zero for $j>0$. Monic division is integral, and at $x=h$ the derivative of the denominator is $\pm(h-1)!(j-1-h)!$, which divides $(j-2)!$.
\end{proof}

\begin{lemma}[Two independent columns]\label{seeds}
We have $G_{pn+i}\equiv G_nG_i\bmod p$ for $n\ge0$ and $0\le i<p$, and $G_{p-1}\equiv\eps\bmod p$. There exists $m_2\in\{2,3\}$ such that the matrices
\[
 X_j=(X(p^j),X(m_2p^j))\qquad(j\ge1)
\]
have inverses bounded independently of $j$.
\end{lemma}
\begin{proof}
Lemma~\ref{units} gives $h_{pk}\equiv h_k\bmod p$ by the factorial ratio. Factoring off $h_{pk}$ shows $h_{pk+t}\equiv h_kh_t$ for $0\le t<p$ because the new denominator is a unit. Comparing coefficients in $(1+z)^{pn+i}\equiv(1+z^p)^n(1+z)^i$ gives the asserted product for $G$. At the last digit $(-1)^k\binom{p-1}k\equiv1$. Reducing the two upper parameters to $-r,1+r$ and applying Vandermonde yields $G_{p-1}\equiv(-1)^r$. Hence
\begin{equation}\label{lucas}
 X(pn)\equiv\diag(1,\eps)X(n)\pmod p\quad(n\ge1).
\end{equation}
If both possible determinants vanish at level zero, then $G_i\equiv u^i$ for $0\le i\le3$, $u=G_1$. If $u=0$ the recurrence at one contradicts $c\ne0$ in $\Fp$.
Otherwise $(x+1)^2u^2-Q(x)u+cx^2$ vanishes at $0,1,2$, forcing its leading coefficient $(u-C)^2$ to vanish. This is impossible unless $p\mid\tau$. Thus \eqref{lucas} preserves a unit determinant except possibly for $d=6,p=5$.

In this last case $h_j\equiv0\bmod5$ for $1\le j<5$ since $b=5/6$, hence for all $j>0$ by the digit product. Since $q\equiv1\bmod25$, the factorial argument gives $h_{5k}\equiv h_k\bmod25$. For $k,j>0$ with $j<5$, $h_{5k+j}\equiv0\bmod25$ by the extra factor $b+5k$. Moreover
\[
 \binom{5n-1}{5k}=\binom{n-1}k
 \prod_{\substack{1\le i\le5k\\5\nmid i}}(1-5n/i)
 \equiv\binom{n-1}k\pmod{25},
\]
by grouping the unit factors in complete blocks. In the transform at $5n-1$ the indices $5k$ therefore contribute $G_{n-1}$ modulo $25$. The only remaining indices $1\le j<5$ contribute $C^{n-1}(G_4-1)$ since $C^4\equiv1\bmod25$ and the binomials need only be taken modulo five. As $G_{n-1}\equiv C^{n-1}\bmod5$, we obtain $G_{5n-1}\equiv G_4G_{n-1}\bmod25$. Proposition~\ref{digit} gives $G_{5n}\equiv G_n\bmod25$. Direct evaluation of the defining sums gives $(G_5,G_4,G_{10},G_9)\equiv(22,1,19,22)\bmod25$. The determinant at level one is $15\bmod25$ and retains valuation one at all levels. This suffices by the adjugate formula.
\end{proof}

\section{From digit sums to an analytic matrix}
The reduction of high moments introduces apparent poles at positive integers. Following \cite[Proposition~3.1]{PM}, we first compare formal expansions along two sequences tending to each integer. We give the estimates because the precision in Theorem~\ref{B} requires control after polynomial division.

\begin{proposition}\label{analytic}
There is a matrix $T(x)$ of restricted series over $\Qp$ with
\begin{gather}
 T(x+1)L(x)=M_p(px)T(x),\qquad T(n)X(n)=X(pn)\quad(n\ge0),\label{inter}\\
 (1,0)T(x)\equiv (1,p^2\eps CE x^2)\pmod{p^3}
 \quad\text{coefficientwise}.\label{mod3}
\end{gather}
\end{proposition}
\begin{proof}
\emph{Reduction by degree.}
In the homogeneous component of degree $N$ of $W_i$ replace $x^{N-j}t^j$ by $x^{N-j}U_j(x)$, obtaining $V_{i,N}$. Form
\[
 T_N=\begin{pmatrix}
 V_{0,N}\\
 C^{-1}(V_{0,N}-V_{1,N}/(px))
 \end{pmatrix}.
\]
Its poles are simple and belong to $0,\ldots,N$, with zero possible only in the second row. In the $V$ rows the polynomial parts have coefficient valuation at least $2N/5$ and the residues at least $2N/5-N/4$, by Lemma~\ref{reduce} and $\vp(j!)\le j/(p-1)$. Multiplication by $1/(px)$ costs at most $1+\log_p(N+1)$ more, using $1/(x(x-h))=(1/(x-h)-1/x)/h$ at each positive pole. Thus the polynomial parts and all residues of $T_N$ have valuation at least $\delta N-D_0$ for some $\delta>0,D_0$ independent of $N$.
In particular their sums at a fixed pole converge. The polynomial parts have degrees at most $N$ and sum to a restricted matrix.

For a positive integer $n$ we may reduce through degree $\lfloor n/2\rfloor$.
The two block identities and the tail bound $2N/5$ before reduction show that for some $\eta>0$ and all sufficiently large $n$,
\begin{equation}\label{cut}
 \sum_{N\le n/2}T_N(n)X(n)-X(pn)\in p^{\lfloor\eta n\rfloor}\Zp^2.
\end{equation}
Indeed the weights are integral and the sole division by $pn$ costs at most $1+\log_p n$.

\emph{Formal comparison.}
For any integer $a_0\ge0$, expand each $T_N(a_0+z)$ at zero and sum coefficientwise to obtain $\mathcal T_{a_0}(z)$, a formal Laurent matrix with at most a simple pole. A coefficient of order $k\ge0$ from a pole $h\ne a_0$ loses at most $(k+1)\log_p(N+a_0+1)$ digits, absorbed by the linear estimate.
For $z=m p^j$, $m=1,m_2$, $n=a_0+z$, the truncation through order $k$ of $\mathcal T_{a_0}$ agrees with the partial matrix in \eqref{cut} to valuation at least $(k+1)j-O_{a_0,k}(1)$ as $j\to\infty$. Here are details. For $N\le p^j/2$ and sufficiently large $j$, every nonzero $a_0-h$ in the expansion has valuation less than $j$. The geometric remainder for $(a_0-h+z)^{-1}$ has valuation at least
\[
 (k+1)j-(k+2)\log_p(N+a_0+1).
\]
Multiplying by the residue absorbs the logarithmic loss uniformly in $N$. The pole at $a_0$ is exact and polynomial terms introduce no loss. For $N>p^j/2$ the evaluations up to the cutoff lose at most $\log_p n$ per denominator since $h\le n/2$. The formal truncations lose at most $j+(k+1)\log_p(N+a_0+1)$ digits. Both losses are absorbed by $\delta N-D_0$. The non-Archimedean triangle inequality gives the asserted comparison.

By the recurrence at $n$ and at $pn$, the formal matrix
\[
 \big(\mathcal T_{a_0+1}(z)L(a_0+z)-M_p(p(a_0+z))\mathcal T_{a_0}(z)\big)M_{a_0}(z)
\]
annihilates $X(mp^j)$ to arbitrary asymptotic order at $z=mp^j$. More precisely, its truncation through order $k$ gives an error of valuation at least $(k+1)j-O_{a_0,k}(1)$, since the finite recurrence factors are regular there at $z=0$ and may be expanded one order further to account for a possible simple pole. If its leading term were $Hz^l$, dividing by $z^l$ and taking $k>\max(l,0)$ would give $HX_j\to0$. Lemma~\ref{seeds} forces $H=0$. As $M_{a_0}(z)$ is invertible over $\Qp((z))$, the formal intertwining identity follows.

\emph{Residues.}
Let $R_a$ be the summed residue at the positive integer $a$. Taking residues successively for $a\ge1$ gives
\[
 R_a=P_aR_1Q_a^{-1},\qquad P_a=M_{p(a-1)}(p),\qquad Q_a=M_{a-1}(1).
\]
Only $N\ge a$ contribute, so $\vp(R_a)\ge\delta a-D_0$, using entrywise minimum valuation. Telescoping determinants gives
$\det M_j(x)=c^jx^2/(x+j)^2$ and hence $|\det P_a|_p=|\det Q_a|_p=|a|_p^{-2}$.
For $a=p^j$, if $P_aw\to0$ for a fixed column $w$, then $w=0$. Indeed $P_aX(p)=X(pa)$ is integral and has a unit second coordinate by \eqref{lucas}. Taking determinants with this column forces $\det(w,X(p))=0$, and the unit coordinate forces the proportionality factor to vanish.

Apply this observation to $w=R_1X(1)$ since $P_aw=R_aX(a)$. Hence $R_1=z_0 X(1)^\perp$ for a fixed column $z_0$, where $(u,v)^\tr$ has perpendicular row $(-v,u)$. The identity $(Qv)^\perp=\det(Q)v^\perp Q^{-1}$ gives
\[
 R_a=(P_az_0)X(a)^\perp/\det Q_a.
\]
For $a=p^j$ the row has a unit entry. The loss $2j$ from the determinant is dominated by the gain $\delta p^j-D_0$. Thus $P_a z_0\to0$, giving $z_0=0$. All positive residues vanish.

\emph{Removal at zero.}
The estimates for each formal coefficient permit regrouping by pole. Thus every $\mathcal T_{a_0}$ is the expansion of the same restricted sum of polynomial parts plus the possible term $R_0/x$. Call the latter combined matrix $T$. Clearing denominators in the formal identity at zero gives the first identity in \eqref{inter} because a restricted series is determined by its coefficients. From $W_0(0,0)=1$ and $U_j(0)=0$ for $j>0$, its first row at zero is $(1,0)$.
Write $T(x+1)=M_p(px)T(x)L(x)^{-1}$ at $x=-1$. The second row of $M_p(px)$ is the first of $M_{p-1}(px)$, regular at $x=-1$. Also
\[
 L(x)^{-1}=\begin{pmatrix}0&1\\ -(x+1)^2/(cx^2)&Q(x)/(cx^2)\end{pmatrix}
\]
is regular there with zero first column. Thus the second row of $T$ is regular at zero and $T_{21}(0)=0$. Since $X(0)=(1,0)^\tr$, iteration gives the second assertion of \eqref{inter}.

\emph{Precision after reduction.}
The first row is the sum of polynomial parts of $V_{0,N}$. The operations taking these parts are integral by Lemma~\ref{reduce}. Every error term in \eqref{mainW} thus contributes a multiple of $p^3$. The surviving terms $1,x(x-t)$ reduce to $U_0$ and $x^2U_0-xU_1=(0,Cx^2)$. This proves \eqref{mod3}.
\end{proof}

\begin{lemma}[Reflection and the double zero]\label{sym}
With $J_0=\left(\begin{smallmatrix}0&1\\1/c&0\end{smallmatrix}\right)$ one has
\begin{align}
 T(0)&=\diag(1,\eps),&
 \det T(x)&=\eps q^{2x},&
 T(x)&=\eps q^{2x}J_0T(-x)J_0^{-1}.\label{refl}
\end{align}
In addition $T'_{11}(0)=T'_{12}(0)=0$.
\end{lemma}
\begin{proof}
Write $T_{22}(0)=\kappa$. The second coordinate of $X(p^j)$ is a unit and its ratio at successive levels is $\eps$ modulo $p$. Since $T_{21}(p^j)\to0$ and $G_{p^j}$ is integral, \eqref{inter} implies $\kappa\equiv\eps\bmod p$. Taking determinants and cancelling $x^2/(x+1)^2$ gives
$\det T(x+1)=c^{p-1}\det T(x)$. Iteration and continuity give $\det T(x)=\kappa q^{2x}$.

The identity $Q(-1-x)=Q(x)$ gives by multiplication
\[
 J_0L(-1-x)J_0^{-1}=cL(x)^{-1},\qquad
 J_0M_p(-p-px)J_0^{-1}=c^p M_p(px)^{-1}.
\]
The order in the second product reverses under the change of arguments.
Substitute $-1-x$ in \eqref{inter} and conjugate by $J_0$. Since $q^2=c^{p-1}$, the matrix
$\widetilde T(x)=\kappa^{-1}q^{2x}J_0T(-x)J_0^{-1}$ satisfies the same recurrence as $T$. Both send $X(0)$ to itself and hence agree on $X(n)$ at every nonnegative integer $n$. If $\widetilde T-T$ had a first nonzero Taylor coefficient $H$ at degree $l$, dividing the relations at $x=mp^j$ by $x^l$ for the two seeds of Lemma~\ref{seeds} would give $HX_j\to0$. This is impossible. Evaluation at zero gives $\kappa^2=1$, so $\kappa=\eps$.

The second column of $T(x+1)L(x)$ vanishes to order at least two at zero. In $M_p(px)=L(px+p-1)\cdots L(px)$ the rightmost factor has the same property and the other factors are regular there. The first column at zero is $X(p)$, nonzero since $G_{p-1}$ is a unit by Lemma~\ref{seeds}. Since $T_{12}(0)=0$, comparison of the linear terms gives $T'_{12}(0)=0$.

Finally, in the recurrence of Lemma~\ref{reduce} the first component of $U'_j(0)$ vanishes for $j\ge2$. Indeed the constant term $-\tau x$ contributes $-\tau$ and the coefficient of $t$ at zero is $\tau$, contributing $\tau$ from $U_1$. Higher terms vanish by induction. Thus the first component derivative of the summed formal row at zero receives only the degree-one terms of $W_0$, each with multiplier one. It equals $(d/dx)W_0(x,x)|_{x=0}=0$ by Proposition~\ref{digit}.
\end{proof}

\section{The two congruences}\label{proofs}
We now use the determinant to remove a possible quadratic term on the diagonal. This is the step giving the improved remainder.
\begin{proof}[Proof of Theorem~\ref{B}]
Write $A(x)=T_{11}(x)$ and $D_1(x)=T_{12}(x)$. By \eqref{refl},
\[
 T(x)=\begin{pmatrix}
 A(x)&D_1(x)\\
 \eps q^{2x}D_1(-x)/C^2&\eps q^{2x} A(-x)
 \end{pmatrix},\qquad
 A(x)A(-x)-C^{-2}D_1(x)D_1(-x)=1.
\]
Since $D_1$ vanishes to order two and $A(0)=1,A'(0)=0$, the degree-two coefficient on the left is $2[x^2]A(x)$, which therefore vanishes. Set $\lambda=p^{-2}[x^2]D_1(x)$. By \eqref{mod3},
\[
 \lambda\equiv\eps CE\pmod p,\qquad
 A(x)-1,\ D_1(x)-p^2\lambda x^2\ \in p^3x^3\Zp\langle x\rangle .
\]
Substitution in $T(n)X(n)=X(pn)$ gives \eqref{br} and \eqref{bt}, since $q^{2n}$ and $C$ are units and $X(n)$ is integral. For $N=p^s$, \eqref{lucas} gives $G_{N-1}\equiv\eps^s\bmod p$. Division in \eqref{br} then gives the stated approximation modulo $p^{s+1}$. Since $s$ is arbitrary this also proves uniqueness.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{A}]
Reduce the factors multiplying $p^2n^2$ modulo $p$ in Theorem~\ref{B}. They become $\eps CE$ and $\eps(\eps CE)/C^2=E/C$, respectively. The full multiplier of $G_{n-1}$ in \eqref{bt} stays unchanged. This proves both assertions.
\end{proof}
For $n=mp^{h-1}$ one can use $G_{n-1}\equiv\eps^{h-1}G_{m-1}$ and $G_n\equiv G_m\bmod p$ in the correction terms by \eqref{lucas}. Thus the two corrections modulo $p^{2h+1}$ take the forms
\[
 m^2p^{2h}\eps^{h}CEG_{m-1},
 \qquad m^2p^{2h} E G_m/C.
\]
If $G_N$ is a unit, \eqref{bt} gives an independent approximation to $\lambda$ by dividing its left side by $\eps q^{2N}p^2N^2G_N/C^2$. The first approximation remains available even when $p\mid G_1$.

\section{Specializations and checks}\label{examples}
\begin{proof}[Proof of Corollary~\ref{C}]
Let $k=p-3$. Taking even parts of $2e^t/(1+e^{dt})$ for $d=2,3,4$ gives the three generating functions in the introduction. For example $(e^t+e^{2t})/(1+e^{3t})=1/(2\cosh t-1)$. Consequently
\[
 \E_k(1/2)=2^{-k}e,\qquad \E_k(1/3)=3^{-k}u,\qquad \E_k(1/4)=4^{-k}v.
\]
The generating series also gives
$\E_k(x)=3^k\sum_{j=0}^2(-1)^j\E_k((x+j)/3)$ by summing a three-term geometric series. Taking $x=1/2$ gives $2\E_k(1/6)=(1+3^{-k})\E_k(1/2)$ by reflection. Thus the four reductions of $E$ are $4e,9u,16v,20e$.
The residues $r$ are $\lfloor p/d\rfloor$ or its complement $p-1-\lfloor p/d\rfloor$ since $p\equiv\pm1\bmod d$. These have the same parity, giving $\eps_3=(-1)^{\lfloor p/3\rfloor}$ and $\eps_6=\eps_2=(-1)^{(p-1)/2}$ by the four classes modulo twelve.

For $n=2$ the coefficients of $p^2$ in \eqref{term} are $4G_2 E/C$. Using the table, their numerical factors are $164,660,2980,82580/3$. In \eqref{rad} the factors for $n=2,d=2,3$ are $4\cdot16\cdot4\cdot12$ and $4\cdot27\cdot9\cdot21$ after removing the signs and Euler values. For $d=2,n=3$ the recurrence gives $G_3=2352$ and $9\cdot16\cdot4\cdot164=94464$. This proves Corollary~\ref{C}.
\end{proof}

For example, for $d=6,p=5$ the correction vanishes modulo $125$ since $E\equiv20e\equiv0\bmod5$. With $n=2$ and $q\equiv1\bmod125$, this gives $(G_9,G_{10})\equiv(372,148644)\equiv(122,19)$. In contrast, for $d=4,p=5$ one has $\eps=-1$, $q\equiv91\bmod125$, $v=-3$ and $E\equiv2\bmod5$. Thus $G_9\equiv-52\cdot91^4+2980\cdot25(-3)\equiv28$ and $G_{10}\equiv2980-64\cdot2\cdot100\cdot52\equiv5\bmod125$. Neither computation divides by $G_2$.

The formula for $\lambda$ requires one tower of values. It does not identify higher digits of $\lambda$ in terms of Euler polynomials. The independence of this scalar from the multiplier in the two congruences is what allows one tower to control the others.

\section{Code and reproducibility}
The companion files are archived at Zenodo, \href{https://doi.org/10.5281/zenodo.25765547}{doi:10.5281/zenodo.25765547}, directory \texttt{N22/}.

Run \texttt{python3 check.py} with Python 3.9 or later. The script compares 320 pairs computed by direct sums with the recurrence. It then checks both coordinates of Theorems~\ref{A} and~\ref{B} on 1,520 triples $(d,p,n)$ with $5\le p\le101$ and $1\le 1+\vp(n)\le5$. It computes the Euler polynomial separately and estimates $\lambda$ at each precision using only the right coordinate for $N=p^{\vp(n)}$. Thus the right-coordinate test there is a normalization, whereas the left coordinate and the other multipliers test the prediction. All computations use integers. The proofs do not depend on these tests.

\section*{Provenance statement}
OpenAI's ChatGPT and Codex assisted with derivations, literature searches, writing and checks. The text mixes human-written and AI-generated material. The authors report partial human understanding; independent human verification of the complete argument remains pending.

\end{document}